\documentclass[11pt]{article}

\usepackage[letterpaper,hmargin=1.02in,vmargin=0.80in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{graphicx,caption,placeins}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={Local discharge and eigenvalue gaps in quantum charge cascades},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\D}{\mathcal D}
\newcommand{\LL}{\mathcal L}
\newcommand{\one}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\Rea}{Re}
\allowdisplaybreaks[2]
\title{Local discharge and eigenvalue gaps in quantum charge cascades}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In a biased chain of three-state sites, the last occupation takes at least exponentially long to discharge although the full Lindblad eigenvalue gap stays bounded below. We prove this for a dissipative spin-one breakdown rule with weak coherent coupling. Reversible boundary replenishment gives a faithful example at the cost of doubly exponentially small stationary weights. For unital dynamics we instead bound the smallest nonzero real part by testing a charge against the symmetric part of the generator. We use a signed-trace estimate for inverse powers; the relative norm of the skew part gives a sufficient condition for a fractional power of the dimension. Charge covariance reduces this dimension to the number of equal-charge pairs of digit strings, less the stationary direction. For a primitive chain with paired jumps, the resulting full-gap upper bound decays exponentially at weak coupling in radix two and at every fixed coupling in each higher radix. For the wider comparison class, covariance, coercivity on the neutral traceless space, a length-independent sector bound and bounded charge energy suffice. Our bounds do not settle the unital qutrit case at strong coherent coupling.
\end{abstract}

\section{A boundary clock and a spectral question}\label{s:intro}
Put a digit in $\{0,1,2\}$ at each of $N$ sites. An allowed move turns $(0,k)$ into $(2,k-1)$ on adjacent sites. One unit at site $i+1$ is worth two at site $i$. Eventually a unit can leave the chain through site 1. Even if all allowed transitions have rates of order one, this boundary can discharge only order one units of the \emph{weighted} stock per unit time. Starting from a full chain, the mean occupation of the last digit cannot fall by half before a time proportional to $2^N$. The measured observable is the normalized last occupation $n_N/2$, which has norm one, not a sum whose norm grows with $N$.

Does this fact put an eigenvalue exponentially close to zero? It depends both on the stationary state and on the directionality of the generator. For a finite generator $G$ with simple stationary eigenvalue zero, write
\[
 \Delta(G)=\min_{\lambda\in\spec(-G),\,\lambda\ne0}\Rea\lambda .
\]
A full quantum gap means that \emph{all} operator directions, including off-diagonal coherences, enter the minimum. For a nonnormal generator it need not equal the symmetric (Poincar\'e) gap or the smallest singular value on the stationary complement. A large prefactor in the decay of a local observable can coexist with a length-independent asymptotic rate.

Sections~\ref{s:absorbing} and \ref{s:faithful} exhibit such a separation. A biased split/merge rule directs stock to the boundary. The first occupied site has a uniform drift toward the outlet in each sector before the next drain. Restoring the drain couples sectors only downwards. This gives a full-gap lower bound even with a small coherent split/merge drive. A weak birth process removes the absorbing state without removing exponential delay. Its stationary profile identifies the price of this construction.

At a uniform stationary state a different argument is needed. For a charge whose variance grows like $b^{2N}$ the symmetric Rayleigh quotient is small. This alone only bounds the smallest eigenvalue of the symmetric part from above. That eigenvalue is a lower bound, not an upper bound, for the real-part gap on the traceless space. Theorem~\ref{t:moment} instead controls traces of inverse powers of a nonnormal generator. The order $p$ costs a factor $m^{1/p}$ in dimension $m$, subject to a quantitative sector condition. Section~\ref{s:q} verifies that condition on an explicit unital model. In Section~\ref{s:count} charge covariance identifies the correct smaller space for the test. The distinction between one digit string and a \emph{pair} of strings matters: coherent operators between different strings of the same charge must be counted. Section~\ref{s:class} gives related classical comparisons, including a globally balanced case for which the local terms are not individually balanced.

\paragraph{Relation to prior work.}
Wang et al.~\cite{wang} study the same binary-weight spin-one conversion and slow boundary thermalization (see their Eq.~(13), Fig.~4 and Appendix~D). We use that charge and discharge mechanism, not a new symmetry or a new phase. Our positive result concerns the full eigenvalue gap of a specified biased continuous-time generator. Haga et al.~\cite{haga} related local relaxation delay to Liouvillian boundary localization, and Mori and Shirai~\cite{mori} identified exceptionally large mode coefficients in boundary relaxation. Our reversible example identifies the conditioning explicitly. Mehta and Schulman~\cite{mehta} constructed doubly stochastic matrices whose nontrivial eigenvalues vanish despite small expansion. Uniform stationarity by itself cannot supply the missing comparison with eigenvalues. The bounded-cycle sector method has a classical precedent in Landim and Xu~\cite{landim}. Our count in radix two is exactly a second moment of Stanley's Stern array~\cite{stanley}; Defant~\cite{defant} studies related higher-radix overexpansions by transfer matrices. We use these counts to bound the dimension entering a dissipative spectral estimate.

\section{Biased discharge without a slow eigenvalue}\label{s:absorbing}
For the binary-weight chain let $n_i$ be the diagonal digit observable. On each bond $i,i+1$, $1\le i<N$, take
\[
 J_{i,k}=\ket{2,k-1}\bra{0,k},\qquad k=1,2.
\]
All local operators are implicitly tensored with identities on the remaining sites. With $D_k=\ket{k-1}\bra{k}$ on site 1 and
$\D[J](\rho)=J\rho J^\dagger-\{J^\dagger J,\rho\}/2$, the Schr\"odinger generator is
\begin{align}
 \LL(\rho)&=-i[H,\rho]+\sum_{i,k}(f\D[J_{i,k}]+r\D[J_{i,k}^\dagger])(\rho)
                  +d\sum_k\D[D_k](\rho),\label{eq:bias}\\
 H&=h\sum_{i,k}(J_{i,k}+J_{i,k}^\dagger).\notag
\end{align}
Here $f>r\ge0$, $d>0$ and $h\in\mathbb R$ are independent of length. At $h=0$ populations evolve classically by the corresponding jumps. The drain has rate $d$ whenever $n_1>0$, not rate $dn_1$.

\paragraph{Capacity.}
Put $W=\sum_i2^{i-1}n_i$ and $W_* =2(2^N-1)$. The identity
$\LL^*W=-d\one_{\{n_1>0\}}$ and the diagonal inequality
$2^{i-1}(2-n_i)\le W_*-W$ give, from the all-full product state,
\begin{equation}
 \E[n_i(t)/2]\ge 1-dt/2^i.\label{eq:cap}
\end{equation}
Hence at the last site the time for the normalized mean $\E[n_N(t)/2]$ to reach $\varepsilon\in(0,1)$ is at least $(1-\varepsilon)2^N/d$ when the stationary state is vacuum. An increasing function of $W$ with Lipschitz constant one loses at most $d$ per unit time in expectation. Indeed only the drain changes its value, by at most one. Apply this to $F(W)=(W-(2^N-2))_+$. Since the first $N-1$ sites hold at most $2^N-2$, $n_N/2\ge F(W)/2^N$. In the maximally mixed initial product state, conditioning on $n_N=2$ gives $\E F(W)\ge (2^{N-1}+1)/3$. Therefore
\begin{equation}
 \E[n_N(t)/2]\ge \tfrac16+\tfrac{1}{3\cdot 2^N}-dt/2^N.\label{eq:mixed}
\end{equation}
This mixed state is a quench for \eqref{eq:bias}, not an already equilibrated state.

\begin{theorem}[Biased cascade]\label{t:biased}
For $z>1$ define
\[
 \delta=\min\{f(1-z^{-1})-r(z-1),\ d-r(z-1)\},
 \qquad u_h=2|h|(\sqrt z-1/\sqrt z).
\]
If $\delta>0$, the absorbing classical chain has gap at least $\delta$. If $\delta>u_h$, \eqref{eq:bias} has a unique vacuum stationary state and full gap at least $(\delta-u_h)/2$. Both bounds hold for every $N$.
\end{theorem}
\begin{proof}
First suppress recycling at the drain, keeping the loss of mass that it causes. In a classical sector of charge $w>0$, write $m=\min\{i:n_i>0\}$ and $V=z^{m-1}$. When $m>1$ the split immediately to the left lowers $m$ by one at rate $f$. The only merge that can raise it is at $m$, by one step at rate at most $r$. Other moves do not affect $m$. If $m=1$ there is no leftward move, but the sector loses mass at rate $d$. Thus the killed backward generator $K$ satisfies $KV\le-\delta V$. Positivity implies $e^{tK}\one\le e^{tK} V\le e^{-\delta t}V$. Every survival probability is at most $z^{N-1}e^{-\delta t}$. Such a bound on the positive semigroup bounds the real part of each eigenvalue by $-\delta$ even though its prefactor depends on $N$. Restoring recycling makes the population generator triangular by charge. Vacuum is the only zero block, since it is a single state. For $f>r$, $z$ close enough to 1 makes $\delta>0$. At $r=0$ splits strictly decrease the configuration in order read from the high-weight end and each drain reduces charge. All nonzero eigenvalues are then negative exit rates. The smallest exit rate is $\min(f,d)$ for $N\ge2$ (witness a lone particle at site 2 or at site 1), and $d$ for $N=1$.

For general $h$, denote the completely positive no-drain semigroup by $T_t$. Its generator omits $dD_k\rho D_k^\dagger$ but keeps the anticommutators. Complete positivity follows by the usual no-jump propagation with the non-Hermitian loss and the time-ordered sum of retained jump trajectories. The dynamics is block preserving on $\mathcal B(\mathcal H_{w'},\mathcal H_w)$, where $\mathcal H_w=\ker(W-wI)$. On each occupied Hilbert sector the diagonal $V$ obeys the classical adjoint inequality before adding the Hamiltonian. In the basis of configurations each off-diagonal entry of $V^{-1/2}i[H,V]V^{-1/2}$ is zero unless a single move changes $m$. There are at most two such neighbors in a row, and each entry has modulus $|h|(\sqrt z-1/\sqrt z)$. The Hermitian row-sum bound gives norm at most $u_h$. Positivity of $T_t^*$ now gives
\[
 \Tr T_t(\ket u\bra u)\le z^{N-1}e^{-(\delta-u_h)t}
\]
for every unit vector $u$ of positive charge. For the vacuum the trace is one. If $T_t(\rho)=\sum_\alpha M_\alpha\rho M_\alpha^\dagger$, the trace norm of $T_t(\ket u\bra v)$ is at most
\[
 \sum_\alpha \norm{M_\alpha u}\norm{M_\alpha v}
 \le \left(\Tr T_t(\ket u\bra u)\Tr T_t(\ket v\bra v)\right)^{1/2}.
\]
By linearity and finite-dimensional norm equivalence this controls the decay exponent of every cross block. It is at least $(\delta-u_h)/2$ if either charge is positive. Recycling lowers both charge indices by one, leaving these diagonal blocks unchanged in order of $w+w'$. The spectrum is their union, including one stationary eigenvalue from the vacuum-vacuum block.
\end{proof}

For $f=d=1$, $r=1/4$, $z=2$, one gets $\delta=1/4$. With $z=3/2$ and $h=0.1$ the full quantum lower bound is $0.0633418\ldots$. There is no assertion of a uniform mixing prefactor. In the classical absorbing chain the mean time to the next drain is bounded above by the integral of $\min(1,z^{N-1}e^{-\delta t})$, or $((N-1)\log z+1)/\delta$. Iterating the strong Markov property for at most $W_*$ drains gives a mean absorption time at most $W_*((N-1)\log z+1)/\delta$. Starting from full occupation requires exactly $W_*$ unit drains to reach vacuum. Their intensity is at most $d$, giving a mean absorption time of at least $W_*/d$. The two estimates fix its exponential base, not a sharp prefactor.

Figure~\ref{fig:boundary-clock} puts the local clock and the spectral estimates on separate axes. Time in the occupation panel is divided by the capacity scale, so equal horizontal positions correspond to different physical times.
 
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/boundary-clock.pdf}
\caption{Absorbing cascade, $f=d=1$ and $r=1/4$. \textbf{A.} From the all-full state with $h=0$, each trace joins 49 matrix-exponential samples, with a marker every sixth sample. The dotted line is $\max(0,1-dt/2^N)$. \textbf{B.} Solid lines join finite gaps: the classical population gap at $h=0$ and the full quantum gap at $h=0.1$. The dotted population and dashed quantum lines give the respective all-length lower bounds $0.25$ and $0.06334\ldots$ from Theorem~\ref{t:biased}.}\label{fig:boundary-clock}
\end{figure}

\section{Replenishment and the price of a uniform gap}\label{s:faithful}
Add a boundary birth $k-1\to k$ at rate $\eta>0$, and initially take $h=0$ and $r>0$. Each configuration can be emptied by forward splits and drains, and every step can now be reversed. The irreducible classical chain is reversible for
\begin{equation}
 \pi(x)=\prod_{i=1}^N\frac{z_i^{x_i}}{1+z_i+z_i^2},\qquad
 q=f/r,\quad z_i=q\bigl(\eta/(dq)\bigr)^{2^{i-1}} .\label{eq:pi}
\end{equation}
In fact boundary balance requires $z_1=\eta/d$, and bulk balance is $z_i^2/z_{i+1}=q$. Births increase both $W$ and $F(W)$, so the lower bounds \eqref{eq:cap} and \eqref{eq:mixed} remain valid.

\begin{prop}\label{t:faithful}
For $r,\eta>0$ and $\delta$ from Theorem~\ref{t:biased}, the replenished classical gap is at least $g=\delta-\eta-\sqrt{2\eta d}$. Its lift to paired quantum jumps with additional independent site dephasing at rate $\gamma>0$ has full gap at least $\min(g,\gamma)$ if $g>0$. The latter bound persists under any Hermitian Hamiltonian commuting with $\pi$. The discharge estimates persist for such a Hamiltonian if it also preserves $W$.
\end{prop}
\begin{proof}
Conjugate the classical backward generator from $L^2(\pi)$ to counting measure by multiplication by $\sqrt\pi$. The resulting symmetric generator has off-diagonal entries $\sqrt{fr}$ on bulk and $\sqrt{\eta d}$ on boundary edges, with unmodified exit diagonals. At $\eta=0$ take the entrywise limit, not a conjugation by a singular density. This limit is the direct sum of vacuum and the symmetric killed charge blocks of Theorem~\ref{t:biased}: on a fixed charge the reversible bulk weight is proportional to $q^{\sum x_i}$. The positive-$\eta$ matrix minus that limit is the following single-site perturbation tensored with identities:
\[
 \begin{pmatrix}
 -\eta&\sqrt{\eta d}&0\\
 \sqrt{\eta d}&-\eta&\sqrt{\eta d}\\
 0&\sqrt{\eta d}&0
 \end{pmatrix}.
\]
Its norm is at most $\eta+\sqrt{2\eta d}$ by splitting off the diagonal. Weyl's inequality for the second-largest eigenvalue proves the first claim.

For the quantum lift use $\eta\sum_k\D[D_k^\dagger]$ and add
$\gamma\sum_i(\sum_{k=0}^2P_{i,k}\rho P_{i,k}-\rho)$, with $P_{i,k}$ the digit projections. The diagonal block is classical. In a matrix-unit basis $\ket x\bra y$ the recycled amplitude for a jump is nonnegative and present only if both configurations admit that same jump. It updates two identical local patterns to the same new pattern. Thus the set of mismatched sites is unchanged, and on such a block each column sum before dephasing is nonpositive: the loss is the average of the two exit rates and the common-jump rate is no larger. A block with $s$ mismatches has in addition the scalar loss $\gamma s$, so its spectral real parts are at most $-\gamma s$.

To include a Hamiltonian use the observable inner product
$\ip{X}{Y}_\pi=\Tr(\pi X^\dagger Y)$. Each bulk jump $J$ has $\pi J=qJ\pi$, and the birth operator has ratio $\eta/d$. In this inner product the adjoint of $X\mapsto J^\dagger XJ$ is the reciprocal of the modular ratio times $X\mapsto JXJ^\dagger$ (cycle the trace and use $\pi J=cJ\pi$). The forward and backward rates are in that ratio. The corresponding anticommutators and the dephasing are self-adjoint because the projections commute with $\pi$. Thus the dissipative observable generator is self-adjoint and coercive with gap at least $\min(g,\gamma)$ on $\ip{I}{X}_\pi=0$. When $[H,\pi]=0$ the commutator $i[H,\cdot]$ is skew-adjoint there and leaves the state invariant. Taking the real part on each eigenvector proves the same full-gap bound.
\end{proof}

For example, on each four-site interval drive the conversion
$\ket{2,0,0,1}\bra{0,1,2,0}+\mathrm{h.c.}$ with fixed coefficient. Both patterns have occupation sum $3$ and local charge $10$, so the drive preserves $W$ as well as $\pi\propto q^{\sum n_i}(z_1/q)^W$. This is a nondiagonal Hamiltonian at arbitrary fixed strength, distinct from the two-site drive in \eqref{eq:bias}. For the rates used above and $\eta=0.01$, $g=0.0985786\ldots$. The stationary distribution has full support, but when $z_1<q$ the far-end probability of a positive digit is doubly exponentially small in length. In this case $\log(1/\pi_{\min})=\Theta(2^N)$ by \eqref{eq:pi}.

For fixed weak birth with $z_1<q$ and $g>0$, the large conditioning cost can be seen in an individual mode. For the classical reversible chain let $P_\lambda$ denote the spectral projection on distributions at a distinct nonzero eigenvalue. At $t=2^{N-2}/d$, \eqref{eq:cap} gives a far-end mean at least $3/4$ while its stationary mean tends to zero. The difference is a sum of at most $3^N$ nonstationary modal contributions of absolute size at most $e^{-gt}\norm{P_\lambda}_{1\to1}$, evaluated on unit initial mass against a norm-one observable. At least one projection therefore has norm bounded below by $\exp(c2^N-O(N))$ for some $c>0$. This example does not require a Jordan block. The corresponding $L^2(\pi)$ relaxation estimate incurs the factor $\pi_{\min}^{-1/2}$ on conversion to worst-case total variation. At fixed temperature a Gibbs law with energy range $O(N)$ on $3^N$ configurations instead has $\log(1/\pi_{\min})=O(N)$. A uniform reversible gap then suffices for $O(N)$ worst-case mixing to fixed accuracy.

At the matched birth rate $\eta/d=q$ every $z_i=q$. Now $\Var_\pi W=\Var_\pi(n_1)(4^N-1)/3$, whereas only site 1 contributes to the Dirichlet energy. In fact the energy is
$\tfrac12(d\pi(n_1>0)+\eta\pi(n_1<2))$, independent of $N$. Reversibility gives $\Delta=O(4^{-N})$. The same simple method does not bound eigenvalues of a nonnormal unital chain.

Figure~\ref{fig:replenishment} contrasts these two choices of boundary birth rate at fixed bulk bias.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/replenishment.pdf}
\caption{Replenishment at fixed $f=d=1$, $r=1/4$ and $h=0$. \textbf{A.} With weak birth, the dotted bound $g\approx 0.09858$ lies below each population gap. At matched fugacity, the dashed charge Rayleigh bound lies above each gap. \textbf{B.} With weak birth, the ordinate is already the logarithmic cost of the least probable configuration, shown on a logarithmic axis. Lines through discrete samples guide the eye. The all-length claims follow from \eqref{eq:pi} and Proposition~\ref{t:faithful}, not from fits.}\label{fig:replenishment}
\end{figure}

\paragraph{Two perturbation tests.}
Instead of the low-end birth, add a birth at the high end with rate $\kappa$ whenever $n_N<2$. At stationarity, balancing $W$ gives
\[
 d\,\Pr(n_1>0)=\kappa 2^{N-1}\Pr(n_N<2).
\]
At fixed $N$ the invariant law tends to vacuum as $\kappa\downarrow0$ (compactness and uniqueness of the unperturbed invariant law). The right derivative of the stationary drain current is therefore $2^{N-1}$. At fixed $\kappa>0$, $\Pr(n_N=2)\ge1-d/(\kappa2^{N-1})$. Neither conclusion claims a gap for the perturbed family. Conversely, if independent bulk losses $a\to a-1$ at rate $\epsilon a$ act at all sites of the absorbing model, then $\frac{d}{dt}\E W\le-\epsilon\E W$. It follows that $\E[n_N(t)/2]\le 2e^{-\epsilon t}$. A fixed symmetry-breaking loss cuts the local lifetime to order $1/\epsilon$ at fixed accuracy.

\FloatBarrier
\section{An inverse-moment test for nonnormal eigenvalues}\label{s:moment}
We turn to obstructions to a \emph{lower} gap bound. Work on a complex finite-dimensional Hilbert space, with the stationary direction already removed. Write $L=S+A$ with $S=S^\dagger>0$ and $A^\dagger=-A$. A sector bound $C$ means that the relative skew operator $B=S^{-1/2}AS^{-1/2}$ has $\norm B\le C$. A bound on $\norm A$ alone does not imply a useful bound on $C$. Let $R(F)=\ip F{SF}/\ip F F$.

\begin{theorem}[Inverse-moment bound]\label{t:moment}
In dimension $m$, for any integer $p\ge1$ put
\[
 q_p(C)=2-\tfrac12\big((1+C)^p+(1-C)^p\big).
\]
If $q_p(C)>0$, then for every $F\ne0$,
\begin{equation}
 \min_{\lambda\in\spec L}\Rea\lambda
 \ \le\ (1+C^2)\left(\frac{m}{q_p(C)}\right)^{1/p}R(F).
 \label{eq:mom}
\end{equation}
No condition is imposed on diagonalizability.
\end{theorem}
\begin{proof}
All eigenvalues have positive real part. Factor $L=S^{1/2}(I+B)S^{1/2}$. With $T=(I-B^2)^{-1}$ and $M=L^{-1}=X+Y$ its Hermitian and skew-Hermitian parts are
\[
 X=S^{-1/2}TS^{-1/2}\succeq (1+C^2)^{-1}S^{-1},\qquad
 Y=-S^{-1/2}BT S^{-1/2}.
\]
Here $T$ commutes with $B$, and the inequality follows from $-B^2=B^\dagger B\preceq C^2 I$. The operator $U=X^{-1/2}S^{-1/2}T^{1/2}$ obeys $UU^\dagger=I$ and is unitary in this finite square space. Consequently $K=X^{-1/2}YX^{-1/2}=-UBU^\dagger$ has norm at most $C$. For the Schatten $p$-norm, H\"older gives
\[
 \norm{Y}_p\le \norm{X^{1/2}}_{2p}^2\norm K
 \le C\norm X_p ,
\]
where $\norm X_p=(\Tr X^p)^{1/p}$.
Expand the trace of $(X+tY)^p$ as a polynomial in a real parameter $t$. Complex conjugation replaces $t$ by $-t$, so every \emph{coefficient} of odd degree has zero real part; individual noncommuting words need not have that property. For a word of degree $k$ in $Y$, the absolute trace is at most $C^k\Tr X^p$ by Schatten H\"older for its $p$ factors. The constant coefficient is $\Tr X^p$, and bounding the total even-degree penalty gives
\[
 \Rea\Tr M^p\ge
 \left(1-\sum_{\substack{2\le k\le p\\k\ {\rm even}}}\binom pk C^k\right)\Tr X^p
 =q_p(C)\Tr X^p .
\]
The min-max principle compares each ordered eigenvalue of $X$ to that of $(1+C^2)^{-1}S^{-1}$. Thus
$\Tr X^p\ge (1+C^2)^{-p}\Tr S^{-p}\ge (1+C^2)^{-p}R(F)^{-p}$.
This uses eigenvalue monotonicity, not operator monotonicity of a power. Triangularizing $L$ gives $\Tr L^{-p}=\sum_j\lambda_j^{-p}$ with algebraic multiplicities. Writing $\Delta=\min_j\Rea\lambda_j>0$, its real part is at most $\sum_j|\lambda_j|^{-p}\le m\Delta^{-p}$. Comparison gives \eqref{eq:mom}.
\end{proof}

Gil'~\cite[Thm.~1.1]{gil} compares Schatten norms of the real and imaginary parts of an operator with sums over the real and imaginary parts of its eigenvalues. For orders greater than one, applying this comparison to the inverse in a sufficiently narrow sector gives the dimension power in \eqref{eq:mom} with a different prefactor. Our proof instead bounds the signed trace directly by Schatten H\"older. The trace estimate also follows by applying Bessis--Moussa--Villani coefficient positivity~\cite{lieb,stahl} to a decomposition along the two boundary rays of the sector.

The first two coefficients are $q_1=1$ and $q_2=1-C^2$. Indeed
$\Rea\Tr M^2=\Tr X^2-\norm{Y}_2^2$. For $L=I+2\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ one obtains $C=2$ and $\Rea\Tr L^{-2}=-6/25$. A first inverse moment is still available at this strength, but unrestricted positivity of the inverse square is false. Further orders give, for instance, $q_3=1-3C^2$ and $q_4=1-6C^2-C^4$.

For a unital trace-preserving quantum family with Hilbert dimension $d_0^N$, the traceless operator space has dimension $d_0^{2N}-1$. Suppose there $S>0$ and the same $C$ works for every $N$. If the uniform-state variance of a centered charge is of order $b^{2N}$ and its symmetric energy stays bounded, then \eqref{eq:mom} gives
\begin{equation}
 \Delta_N=O\!\left((d_0^{2/p}/b^2)^N\right),\qquad q_p(C)>0.
 \label{eq:memory}
\end{equation}
For each fixed $d_0$ and $b>1$, choose $p>\log d_0/\log b$ and then $C$ sufficiently small, since $q_p(0)=1$. This addresses any fixed finite extra local memory \emph{under the resulting small-sector condition}. It makes no dimension-free comparison and gives no large-$C$ conclusion for arbitrary onsite degrees of freedom.

\section{A primitive unital quantum cascade}\label{s:q}
Take an integer radix $b\ge2$, digits $0,\ldots,b$ and
\[
 W=\sum_{i=1}^N b^{i-1}n_i,\quad
 J_{i,k}=\ket{b,k-1}\bra{0,k},\quad D_k=\ket{k-1}\bra{k}_1,\qquad 1\le k\le b .
\]
Here and below, $1\le i<N$ indexes the bonds. Let $\D_\pm[J]=\D[J]+\D[J^\dagger]$. The balanced generator is
\begin{equation}
 \LL_b=-i[H_h,\cdot]+a\sum_{i,k}\D_\pm[J_{i,k}]
                   +d\sum_k\D_\pm[D_k],
 \qquad H_h=h\sum_{i,k}(J_{i,k}+J_{i,k}^\dagger),
 \label{eq:unital}
\end{equation}
where $a,d>0$ and $h$ is real. Use the normalized Hilbert--Schmidt inner product
$\ip XY=(b+1)^{-N}\Tr X^\dagger Y$ and decompose $L=-\LL_b=S+A$. Paired jumps are unital and self-adjoint, so $\rho_\infty=I/(b+1)^N$ is stationary and $S$ consists of the negative paired dissipators.

\begin{lemma}[The sector constant]\label{l:sector}
For \eqref{eq:unital}, $S$ is positive on the traceless space, the semigroup is primitive and
\[
 \abs{\ip X{AY}}\le C\,\ip X{SX}^{1/2}\ip Y{SY}^{1/2},
 \qquad C=2|h|/a .
\]
The displayed constant is attained on a single bulk bond without the boundary.
\end{lemma}
\begin{proof}
For a pair of adjoint jumps the Dirichlet form is proportional to the sum of squared commutator norms with both members. Thus a vector in $\ker S$ commutes with every jump and adjoint. The boundary ladder and its adjoint generate all matrix units on site 1 by multiplication. Its commutant has the form $I_1\otimes X'$. Commuting with $J_{1,k}=\ket b\bra0\otimes\ket{k-1}\bra k$ and its adjoint forces $X'$ to commute with the full ladder on site 2. Induction proves $\ker S=\mathbb CI$. On the traceless space every eigenvalue of $L$ has strictly positive real part, hence the unique full-rank stationary state attracts all states at each fixed length.

For the form bound consider one bond alone. It is a direct sum of $b$ mutually orthogonal active doublets spanned by $\ket{0,k},\ket{b,k-1}$ and a dark remainder. The Hamiltonian is $h\sigma_x$ on each doublet and zero on the remainder. On a doublet the symmetric part annihilates the identity and has eigenvalues $a,a,2a$ on $\sigma_x,\sigma_y,\sigma_z$: the jump recycling exchanges the two diagonal entries and vanishes on the off-diagonal units. The skew part interchanges the $y,z$ axes up to signs with coefficient $2h$, giving relative norm $\sqrt2|h|/a$ there. Between distinct doublets there is no common recycling channel, so $S=aI$ on that rectangular block while the commutator norm is at most $2|h|$. Between an active and a dark space $S=(a/2)I$ and the commutator norm is $|h|$. This block attains the stated value. On dark--dark blocks and the doublet identities the commutator vanishes. These are all blocks, so a relative form bound holds even on the singular local space. Tensoring with spectator sites preserves the bound (expand in an orthonormal operator basis there). Sum the local bounds and use scalar Cauchy--Schwarz over bonds. The boundary adds a nonnegative symmetric form only.
\end{proof}

\paragraph{Charge energy and delay.}
Let $F=W-\Tr(\rho_\infty W)I$. Independent uniform digits have variance $b(b+2)/12$, so
\begin{align}
 \ip FF&=\frac{b(b+2)}{12}\frac{b^{2N}-1}{b^2-1},&
 \ip F{SF}&=\frac{db}{b+1},&
 R_{b,N}&=\frac{12d(b-1)}{(b+2)(b^{2N}-1)} .\label{eq:rq}
\end{align}
Only the boundary contributes to the energy. There are $b$ unit increments and their reverses under the uniform one-site law, and its Dirichlet form is half their rate-weighted mean square. The drift of $W$ is bounded below by $-dI$. With $W_* = b(b^N-1)/(b-1)$, the capacity inequality $b^{N-1}(b-n_N)\le W_*-W$ gives
\[
 \E[n_N(t)/b]\ge1-dt/b^N
\]
from the all-full state. The stationary value is $1/2$. From an identical product preparation with digit mean $\mu$ the right-hand side is instead
\[
 1-\frac{(b-\mu)(1-b^{-N})}{b-1}-\frac{dt}{b^N}.
\]
Thus even a full-rank product preparation can retain a fixed excess above $1/2$ for times of order $b^N$ if $\mu>(b+1)/2$. In radix two, digit probabilities $(0.05,0.15,0.80)$ give $\mu=1.75$. The question concerns the eigenvalue gap in the presence of this delay, not the existence of a slow occupation alone.

\section{Which operator dimension enters the bound?}\label{s:count}
Each jump has definite $W$-charge, zero in the bulk and $\pm1$ at the boundary, and $[H_h,W]=0$. Conjugating a jump by $e^{itW}$ only changes its phase, which disappears from the dissipator. Consequently \eqref{eq:unital} and its adjoint commute with $[W,\cdot]$. The charge-neutral algebra
\[
 \A_0=\ker[W,\cdot]=\bigoplus_w\mathcal B(\mathcal H_w)
\]
reduces $L,S,A$. It contains the test $F$ and the identity. Its dimension is $D_N=\sum_w g_N(w)^2$ with $g_N(w)=\dim\mathcal H_w$. Restricting to the neutral \emph{traceless} space costs $D_N-1$ directions. Its eigenvalues occur in the full spectrum, so an upper bound on its gap gives an upper bound on the full gap. Average charge conservation alone need not yield this reduction.

\begin{lemma}[Equal-charge pairs]\label{l:count}
$D_0=1$, $D_1=b+1$, and
\[
 D_{N+2}=(b+3)D_{N+1}-2D_N,\qquad
 D_N\le \rho_b^N,\qquad \rho_b=\frac{b+3+\sqrt{(b+3)^2-8}}2 .
\]
In fact $D_N=\Theta(\rho_b^N)$.
\end{lemma}
\begin{proof}
Encode a pair of equal-weight digit strings $x,y$ from low end to high end by integer carries $c_0=c_N=0$, $bc_{j+1}=c_j+x_{j+1}-y_{j+1}$. Equality of the total charges ensures divisibility at every step by reducing successively modulo $b$. Conversely, multiplying by $b^j$ and summing proves equality when the endpoint carries vanish. Since $|c_j+x_{j+1}-y_{j+1}|\le b+1<2b$ whenever $|c_j|\le1$, integer carries starting at zero stay in $\{-1,0,1\}$. There are $b+1-|u|$ ordered digit pairs of difference $u$ for $|u|\le b$, and zero otherwise. With rows the current carry and columns the next carry, order $-1,0,1$ gives
\[
 T=\begin{pmatrix}2&b&0\\1&b+1&1\\0&b&2\end{pmatrix},
 \qquad D_N=(T^N)_{0,0}.
\]
On vectors $(v,w,v)$ the action on $(v,w)$ is given by
$\left(\begin{smallmatrix}2&b\\2&b+1\end{smallmatrix}\right)$, of trace $b+3$ and determinant 2. Cayley--Hamilton gives the recurrence. If $\sigma_b=2/\rho_b$, then $\sigma_b<b+1<\rho_b$, and
\[
 D_N=\frac{b+1-\sigma_b}{\rho_b-\sigma_b}\rho_b^N+
     \frac{\rho_b-b-1}{\rho_b-\sigma_b}\sigma_b^N.
\]
The coefficients are positive and sum to one, proving both estimates.
\end{proof}

In radix two, $g_N(w)$ is the coefficient of $x^w$ in
$\prod_{j=0}^{N-1}(1+x^{2^j}+x^{2^{j+1}})$. The equal-charge counts
$1,3,13,59,269,\ldots$ are Stanley's $u_2(N)$~\cite[Eq.~(3)]{stanley}. In higher radix the same reasoning counts bounded-multiplicity expansions in powers of $b$; such representations and transfer-matrix methods occur in~\cite{defant}. The issue here is how that count competes with the squared charge scale in a full eigenvalue estimate.

\begin{theorem}[Unital spectral obstruction]\label{t:unital}
For \eqref{eq:unital}, $C=2|h|/a$, and each integer $p$ with $q_p(C)>0$,
\begin{equation}
 \Delta(\LL_b)\le (1+C^2)
 \left(\frac{D_N-1}{q_p(C)}\right)^{1/p}R_{b,N} .\label{eq:neutral}
\end{equation}
In radix two, if $|h|<a/2$, the gap is $O((\sqrt{\rho_2}/4)^N)$. For every fixed $b\ge3$ and every fixed $h/a$, it is $O((\rho_b/b^2)^N)$. These are upper bounds on the full real-part gap, not asymptotic equalities.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{t:moment} on the traceless neutral subspace with the sector bound of Lemma~\ref{l:sector} and the energy and variance in \eqref{eq:rq}. In radix two choose $p=2$ to obtain
\[
 \Delta(\LL_2)\le\frac{3d(1+C^2)}{\sqrt{1-C^2}}\,
                 \frac{\sqrt{D_N-1}}{4^N-1}.
\]
Here $\sqrt{\rho_2}/4=0.5339448\ldots$. Without covariance the full traceless dimension $9^N-1$ would give the weaker base $3/4$. At $h=a/4$ we have $q_3(1/2)=1/4$, so the base improves to $\rho_2^{1/3}/4$. For $b\ge3$ choose $p=1$. No smallness restriction remains, and $\rho_b<b+3<b^2$ in this range. In radix three the base is $(3+\sqrt7)/9=0.6273057\ldots$. All prefactors may depend on the fixed rates.
\end{proof}

In particular, moving from $b=2$ to $b=3$ changes what the \emph{first} moment can establish. For $b=2$ its neutral dimension grows with base $(5+\sqrt{17})/2>4$. It proves no all-strength exponential upper bound there. Neither the bound \eqref{eq:neutral} nor finite spectra assert a matching asymptotic law.

In \eqref{eq:unital} the Hamiltonian commutes with the charge. Testing the identity for the symmetric part of the inverse given by Duncan, Leli\`evre and Pavliotis~\cite[Lemma~3, Eq.~(29)]{dlp} on this charge gives the higher-radix first-moment conclusion without estimating the skew part on every operator. For the matrix identity and sector comparison see Drury and Lin~\cite[proof of Thm.~3.1]{drury}. Lemma~\ref{l:sector} gives a bound for every pair of test operators.

Figure~\ref{fig:neutral-count} isolates the two competing factors in \eqref{eq:neutral}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/neutral-count.pdf}
\caption{Exact carries and the dimension cost. Each marker shows $(D_N-1)^{1/p}/(b^{2N}-1)$ from enumeration of equal-charge pairs, not a measured eigenvalue. Length-independent prefactors are omitted. The $p=2$ estimate requires $C<1$ in either panel. The first-moment factor grows in radix two and decays in radix three at large $N$. The factor is independent of $C$; the first-moment bound applies for every fixed finite $C$. The horizontal dotted line marks one, not a bound on a gap.}\label{fig:neutral-count}
\end{figure}

\paragraph{Comparison noise.}
The same count applies to any primitive unital, charge-covariant family on these digits with $S>0$ on the tested neutral traceless space, uniformly bounded sector constant there and $\ip W{SW}=O(1)$. The uniform-state variance is unchanged. For $b\ge3$ the first moment again forces closure for any \emph{fixed} such constant. Here is one local sufficient condition. On each fixed-size bulk interaction window let $P_w$ be its charge projections. Add the comparison dissipator $\epsilon(\mathcal E-I)$ for fixed $\epsilon>0$, where
\[
 \mathcal E(X)=\sum_w \frac{\Tr(P_w X)}{\Tr P_w}P_w .
\]
It is an orthogonal projection in Hilbert--Schmidt space and a unital channel, realized by all within-sector matrix units divided by the square root of the sector dimension. Its fixed space is the span of $\{P_w\}$. Suppose the original terms are uniformly bounded, each term is trace preserving and unital, and each bulk jump and Hamiltonian commutes with its window charge. Both a term and its adjoint kill all $P_w$: charge commutation lets one pull $P_w$ through every factor, and the remaining expression vanishes on the identity. Hence the skew part annihilates the comparison kernel on both sides. On its complement the comparison form is $\epsilon$ times the squared norm. The local relative form constant is thus finite and uniform for fixed windows and bounded coefficients, with no claim it is small. Write $Q=I-\mathcal E$ on this window and let $A_{\rm loc}=Q A_{\rm loc}Q$ be its skew part. Then $|\ip X{A_{\rm loc}Y}|\le\norm{A_{\rm loc}}\,\norm{QX}\,\norm{QY}$, so the relative constant against the comparison form is at most $\norm{A_{\rm loc}}/\epsilon$.

At the low end use bounded covariant terms on a fixed window and a fixed primitive symmetric comparison bath. Its coercivity constant off the scalars is positive and independent of $N$. Require uniform coverage by the indicated window comparisons, bounded overlap and positivity of $S$ on the global traceless space (as in the explicit cascade). Tensoring the comparisons, summing their inequalities with Cauchy--Schwarz, and using the nonnegative symmetric parts of the genuine unital terms gives the uniform global bound. Only low-weight boundary terms contribute to the charge energy. Thus even an arbitrarily small \emph{fixed} amount of the indicated comparison noise precludes a length-independent full gap at $b\ge3$ in this class. This argument uses finite-dimensional coercivity on fixed windows. It is not a bound for arbitrary Hamiltonians without comparison noise, for charge-breaking perturbations, or for an $N$-dependent window or drive. The upper bound need not be uniform as $\epsilon\downarrow0$.

\section{Classical local balance, with and without a gauge}\label{s:class}
For populations alone the tested Hilbert space is $L^2$ of the uniform measure on configurations. Its mean-zero dimension is $3^N-1$, not $9^N-1$. This difference explains why a first moment already suffices in the classical binary-weight problem.

\begin{prop}\label{t:class}
Consider an irreducible classical chain on $\{0,1,2\}^N$. Suppose it is a sum of generators of range at most $R$ that are individually stationary for their local uniform law, every bulk transition preserves $W=\sum_i2^{i-1}n_i$, and only bounded total rates in a fixed-width low-end region can change $W$. Then $\Delta_N=O((3/4)^N)$ uniformly in $N$. Homogeneity is not required.
\end{prop}
\begin{proof}
In the uniform geometry a locally balanced directed flow is a nonnegative sum of constant-rate directed simple cycles: follow positive edges until a vertex repeats, subtract the smallest flow on the cycle, and repeat. Balance is preserved and at least one edge disappears at each subtraction. For a length-$\ell$ cycle, Fourier eigenvalues of the negative generator, up to its rate, are $1-e^{2\pi i k/\ell}$. The ratio of absolute imaginary part to real part away from the constant is at most $\cot(\pi/\ell)$, zero for $\ell=2$. Both symmetric and skew parts vanish on cycle constants and outside the cycle. This gives a relative form bound on the full local space, also after tensoring by spectators. Applying Cauchy--Schwarz to the cycle forms as in Lemma~\ref{l:sector} gives a global sector constant at most $\cot(\pi/3^R)$; compare the cycle decomposition and sector estimate in~\cite[Lemma~4.1 and Cor.~4.3]{landim}. Irreducibility makes the symmetric part positive off constants. The $p=1$ bound in Theorem~\ref{t:moment} now applies. Under the uniform law $\Var W=2(4^N-1)/9$, and the energy is half the mean rate-weighted squared charge change, bounded by a fixed $K$ at the low end. Thus
\[
 \Delta_N\le \frac{9K(1+C^2)(3^N-1)}{2(4^N-1)} .\qedhere
\]
\end{proof}
For example take reversible split/merge and boundary steps at rate one and arbitrary rates and orientations of three-state directed cycles within fixed local charge sectors. Then $C\le1/\sqrt3$, $K=2/3$, and $\Delta_N\le4(3^N-1)/(4^N-1)$. The dimension argument for a classical digit dimension $d_0$ and radix $b$ similarly yields the base $d_0/b^2$ under the corresponding energy, variance and sector assumptions. Replacing $d_0$ by the quantum Hilbert dimension in this classical argument would miss interconfiguration coherences.

\begin{prop}[Globally balanced comparison]\label{t:gauge}
For every length consider a globally uniformly stationary classical qutrit chain with a fixed translated finite-range, charge-preserving bulk rule and fixed-width bounded boundary rules. Only the low boundary changes $W$. Suppose the physical generator contains a fixed positive multiple $\epsilon$ of reversible nearest-neighbor binary split/merge and site-1 birth/death moves, with the remainder again a genuine Markov generator of the indicated local form. Then $\Delta_N=O((3/4)^N)$, even when the local terms of the remainder are not individually balanced.
\end{prop}
\begin{proof}
The comparison is itself globally uniform, so the remainder is as well. Work with the backward generator, of row sums zero, and let $g(x_1,\dots,x_R)$ be its bulk divergence (incoming minus outgoing). We may take $R\ge2$ by padding the window. In any configuration the sum of the translates of $g$ plus the two boundary divergences vanishes. Repeating a fixed periodic word many times gives a bounded sum of the translated divergences, because only finitely many boundary positions are missing. Dividing by the number of repetitions gives zero sum over one period. Regard length-$R$ words as directed edges from prefix to suffix on the graph of length-$(R-1)$ words. Every directed cycle reads a periodic word and has zero $g$-sum. This graph is strongly connected by suffix shifting, so the path integral from a fixed vertex is independent of path (close both paths with the same return path). Choosing its sign gives $g=h(\mathrm{prefix})-h(\mathrm{suffix})$.

A correction realizing $h$ must also preserve charge. Set $P(t)=1+t+t^2$, $W_j(x)=\sum_{k=1}^j2^{k-1}x_k$, and define
\[
 F_h(t)=\sum_{u}h(u)t^{W_{R-1}(u)},\qquad
 Z(t)=\prod_{j=0}^{R-2}P(t^{2^j}).
\]
Summed over a local charge sector, $g$ is zero since the original transitions stay in that sector. Weighting those sums by $t^{W_R}$ gives
$F_h(t)P(t^{2^{R-1}})=P(t)F_h(t^2)$. The identical relation holds for $Z$, so $F_h/Z$ is unchanged by $t\mapsto t^2$. It is analytic at 0. A first nonconstant coefficient could not agree on both sides, so the ratio is constant. Subtracting that constant from $h$ makes every sector sum of $h$ vanish. Within each sector route the negative part to the positive part as finite flows; the resulting signed divergence $h$ is that of a charge-preserving rate matrix $K$ with zero row sums.

Let $Q$ denote the local bulk term of the remainder and put $T=Q-K_{\rm left}+K_{\rm right}$ on its two overlapping $(R-1)$-site windows. Then $T$ is balanced, preserves charge, and may have signed rates. The added rates telescope over translates and can be absorbed into the boundary terms. For disjoint boundary windows their corrected divergences sum to zero for every configuration, so each is constant and hence zero by its zero total sum. The right boundary still preserves charge. Finitely many shorter lengths only change the constant in the assertion.

On any fixed window the undirected graph of the reversible bulk comparison is connected within each charge sector. To see this, perform forward splits until none is possible. At each step the configuration strictly decreases in lexicographic order read from the high end. A terminal word is a prefix of length $m$ made of $1,2$ followed by zeros. For that prefix the interval of charges is $[2^m-1,2^{m+1}-2]$, and subtracting $2^m-1$ gives a unique $m$-bit expansion. Include the empty prefix for zero charge. Thus each sector has a unique terminal word. The kernel of the local comparison form consists exactly of functions of local charge. At the low end the additional reversible boundary ladder connects all charges by the draining argument. The corrected bulk and right boundary terms have zero row and column sums on every charge sector, and the left term has zero row and column sums. Their skew parts consequently annihilate the corresponding comparison kernels. On the fixed-dimensional complements the positive comparison forms are coercive, giving finite relative constants independent of $N$. Summing over windows counts each comparison edge only a bounded number of times. Finally the \emph{physical} remainder, being globally stationary with genuine nonnegative rates, has nonnegative symmetric Dirichlet form. The total form dominates $\epsilon$ times the comparison form. This proves a length-independent global sector bound without treating the signed pieces as Markov generators. The charge-variance and inverse-trace step of Proposition~\ref{t:class} finishes the proof.
\end{proof}

An explicit test of the distinction takes a two-digit divergence function with $h(2,0)=-h(0,1)=s$ and $h(2,1)=-h(0,2)=t$, zero elsewhere. On triples one can implement $h(\mathrm{prefix})-h(\mathrm{suffix})$ by routing mass within each triple-charge sector as in the proof and canceling with opposite boundary flows. For $(s,t)=(1,-1)$ this gives a nonreversible example. For one such routing the local relative skew norm of the corrected triple operator against unit comparison rates is $0.5$ numerically, whereas at $(1,0),(1,1),(1,2)$ it vanishes to numerical precision for the chosen routing. The latter checks are not an all-routing classification. Proposition~\ref{t:gauge} concerns fixed positive comparison rates and a fixed translated rule. It does not deduce a sector bound from global balance alone.

\section{Finite spectra and failure controls}\label{s:data}
The analytic estimates distinguish what can be measured directly from what is inferred at all lengths. Table~\ref{tab:example} compares the classical absorbing and replenished examples at identical bulk rates. For the absorbing case the eigenvalues were computed from each charge block after replacing paired off-diagonal rates by their geometric mean, leaving exit rates intact. For the replenished reversible chain the same symmetrization applies globally. At $N=6$ direct diagonalization of the nonsymmetric absorbing matrix instead returned $0.1589327$ for the gap, below the proven $1/4$. We exclude that output. Under replenishment, the stationary weights should be computed in logarithms; forming a diagonal symmetrizer from underflowed probabilities is unnecessary.

\begin{table}[ht]
\centering
\caption{Biased population gaps at $f=d=1$, $r=1/4$. The birth rate is zero for the absorbing column and $0.01$ for the last two columns.}\label{tab:example}
\begin{tabular}{rrrr}
\toprule $N$ & Absorbing gap & Replenished gap & $\log\pi_{\min}$\\
\midrule
3 & 0.46466597 & 0.45479054 & $-75.57$\\
4 & 0.39405567 & 0.38826480 & $-168.66$\\
5 & 0.35389591 & 0.35014685 & $-357.62$\\
6 & 0.32869538 & 0.32612971 & $-738.30$\\
\bottomrule
\end{tabular}
\end{table}
For the absorbing quantum model with $h=0.1$ the complete operator spectra at $N=1,2,3$ have one zero each and gaps $0.5,0.5,0.45705465$. For the replenished lift at $\gamma=0.2$, with no Hamiltonian, the corresponding gaps are $0.705,0.58078179,0.45479054$. The four-site drive acts only from $N=4$ onward; its preservation of $W$ and $\pi$ is an exact algebraic test, not a full four-site numerical diagonalization. As a separate boundary-response check, for $N=6$ the drain current divided by a remote source rate of $10^{-6}$ is $31.9999999999$ versus the limiting susceptibility 32. At source rate $0.1$ the far end is full with stationary probability $0.82345$.

\begin{table}[ht]
\centering
\caption{Complete \emph{neutral} gap of the unital model ($a=d=1$), with $D_N$ counting the identity direction as well. The $b=2$, $h=5$ entries are finite-size results outside the weak-sector theorem.}\label{tab:neutral}
\begin{tabular}{rrrrr}
\toprule $b$ & $N$ & $D_N$ & $h=0.25$ & $h=5$\\
\midrule
2&2&13 &0.12317366 &0.17441855\\
2&3&59 &0.02255269 &0.03665765\\
2&4&269&0.00479362 &0.00832755\\
3&2&22 &0.03901345 &0.05035421\\
3&3&124&0.00358018 &0.00494136\\
3&4&700&0.00035581 &0.00049989\\
\bottomrule
\end{tabular}
\end{table}

For Table~\ref{tab:neutral} the operator basis consists of $\ket x\bra y$ with $W(x)=W(y)$. The dimension was checked by exhaustive enumeration for $b=2,3,4,5$ and $N=1,\ldots,6$. On three isolated two-site bonds ($b=2,3,4$, $h=a=1$) direct matrix calculation gives relative norm 2 and kernel-annihilation error below $7\times10^{-16}$. Complete neutral spectra and charge energies were checked for all 24 choices of $b=2,3$, $1\le N\le4$, $h=0.25,1,5$. The largest residual $\norm{L_{\rm tr}L_{\rm tr}^{-1}-I}_{\rm F}$ for the neutral traceless restrictions was below $8\times10^{-13}$ using general complex inversion. An earlier default inversion returned a large residual for one matrix and its outputs were not used. For example, $b=3$, $N=4$, $h=5$ gives a neutral gap $0.0004998920$ despite a local sector bound $C=10$. Numerical proximity to zero at any one length would not replace the all-length upper bound.

Complete \emph{full-space} checks covered the same three strengths at qutrit lengths $1$ through $3$ and radix-three lengths $1,2$. All 15 had one zero eigenvalue, one zero direction of $S$, and no entries connecting distinct operator-charge frequencies. Six evolutions of the all-occupied product state within its invariant neutral space obeyed the capacity bound at five sampled times each. Five larger neutral-block computations targeted only eigenvalues near zero. Even within that block they cannot exclude a slower mode far from the origin in the complex plane, and they do not test charged blocks. For the abstract matrix estimate, 60 finite accretive matrices (dimensions 2 through 20, prescribed sector norms $0.1,0.5,0.9,0.99$) passed the inverse-square and eigenvalue inequalities, and 225 admissible matrix-and-moment combinations with $1\le p\le8$ passed. These are finite checks, not asymptotic fits. Separate numerical records accompany the plate data for the replenished lift, remote-source response, corrected routing norms, full spectra and neutral-state evolutions.

\paragraph{Scope.}
The biased family separates an exponentially long local transient from a full eigenvalue gap. Its faithful extension does so with unusually unfavorable stationary conditioning. The comparison theorems explain why balancing the same cascade is not an innocuous repair: the charge acquires large variance under the uniform state and can detect slow eigenvalues when the available moment beats the operator count. Integer-base exponential symmetry in Hamiltonian spin systems has also been studied by Lian and Bi~\cite{lian}; our higher-radix statement concerns dynamics with the specified covariance, dissipation and sector control, not a Hamiltonian ground-state gap. No argument here decides the strong coherent unital qutrit question in general, proves survival under generic noise, or stores an arbitrary quantum state. Bounds on a discharge time or on a single real-part eigenvalue likewise give no claim of efficient thermalization.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. GPT-6 Astra Max assisted with the original mathematical derivations, extensions, literature analysis and computational checks. Astra 6.2 Ultra assisted with manuscript preparation and verification. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}